\documentclass[11pt]{article}
\usepackage[margin=1in,letterpaper]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,capt-of}
\usepackage{mathpazo}
\usepackage{tikz}
\definecolor{sgc0}{rgb}{0.000,0.000,0.000}
\definecolor{sgc1}{rgb}{0.000,0.286,0.349}
\definecolor{sgc2}{rgb}{0.000,0.365,0.451}
\definecolor{sgc3}{rgb}{0.027,0.553,0.545}
\definecolor{sgc4}{rgb}{0.220,0.278,0.576}
\definecolor{sgc5}{rgb}{0.275,0.502,0.196}
\definecolor{sgc6}{rgb}{0.471,0.271,0.584}
\definecolor{sgc7}{rgb}{0.525,0.298,0.627}
\definecolor{sgc8}{rgb}{0.659,0.796,0.816}
\definecolor{sgc9}{rgb}{0.702,0.239,0.039}
\definecolor{sgc10}{rgb}{0.706,0.761,0.780}
\definecolor{sgc11}{rgb}{0.737,0.282,0.098}
\definecolor{sgc12}{rgb}{0.741,0.271,0.427}
\definecolor{sgc13}{rgb}{0.749,0.514,0.082}
\definecolor{sgc14}{rgb}{0.753,0.286,0.129}
\definecolor{sgc15}{rgb}{0.949,0.961,0.969}
\definecolor{sgc16}{rgb}{1.000,1.000,1.000}
\title{Prime Constellations on Even-Arm Square Spirals\\[2mm]\large Lattice partitions, local correlations and forbidden columns}
\author{Hugejile Liang}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Two neighboring columns of an eight-arm square spiral contain no prime constellation in 10,000 layers. One is ruled out by a congruence modulo 11. The other passes every local test. To distinguish these cases, we partition the square lattice into $2m$ disjoint walks and derive the quadratic index on their eastward runs. We classify the obstructed columns for four choices of prime constellation and compute the covariance of finite sieve densities. Two lanes $i,j$ admit a single integer translation aligning their densities for every finite sieve precisely when $m$ divides $2(i-j)(i+j+1)$. We count these translation classes for every $m$. Numerical comparisons cover 410 lane and column combinations. The results concern local divisibility and finite observations, leaving infinitude of prime values open.
\end{abstract}

\section{Two empty columns}
In lane 1 of the eight-arm example, columns 4 and 5 look alike through layer 10,000. Neither contains a success. In column 4 at least one of the eight labels is divisible by 11 at every positive layer. In column 5 no single prime can exclude every layer. We ask how to read this distinction from the geometry and when two lanes give exactly the same divisibility statistics after a horizontal shift.

\paragraph{Setting.} The square spiral of Stein, Ulam and Wells \cite{stein} displays primes on lattice rays. A double spiral \cite{gen} assigns the same index to opposite sites. We widen each of its two walks into $m$ lanes. This retains half-turn symmetry for every $m$, including cases where equal angular spacing would require a rotation that does not preserve the square lattice. Number the first $m$ lanes from $0$ to $m-1$, followed by their half-turn images in the same order. At step $n\ge0$ on arm $j$ write $Wn+b_j$, with $W$ a positive integer and the $2m$ offsets distinct. A success requires all labels at that index to be prime.

\paragraph{Related work.} Jara-Vera and S\'anchez-\'Avila \cite{jaravera} count prime neighbors of a site in the Ulam spiral. Our sites share a step number and can be far apart. Aletheia-Zomlefer, Fukshansky and Garcia \cite{aletheia}, \S6.6 explain how quadratic polynomials govern rays of the classical spiral. Here a turn changes the length of each lane differently. The resulting linear coefficients determine which lanes can be aligned. Section 6 distinguishes the finite average used here from averages of singular series over translated polynomial families \cite{kowalski}.

\section{A partition for every even number of arms}
\paragraph{Lemma (the two base walks).} Let $A$ start at $(0,0)$ and move north, east, south and west cyclically with lengths $1,2,3,4,\ldots$. Then $A$ and its half-turn $A'=(1,0)-A$ visit every lattice site exactly once between them.

\begin{proof}
After $4k$ runs the position on $A$ is $(-2k,-2k)$. The next four endpoints, obtained by adding the run lengths, are
\[
(-2k,2k+1),\quad (2k+2,2k+1),\quad (2k+2,-2k-2),\quad (-2k-2,-2k-2).
\]
Thus at height $y>0$ the unique horizontal run is on $A$ for odd $y$ and on $A'$ for even $y$. It covers $1-y\le x\le 1+y$. The same endpoints and their half-turns give one vertical run at each $x$, with range $[x,1-x]$ for $x\le0$ and $[-x,x-1]$ for $x\ge1$. At height $y>0$ these runs cover $x\le 1-y$ and $x\ge 1+y$. The two shared endpoints are junctions of consecutive runs of the same walk, visited once. Only vertical runs meet row zero. The half-turn covers the remaining rows.
\end{proof}

\paragraph{Theorem 1.} For every positive integer $m$, the following rule partitions $\mathbb{Z}^2$ into $2m$ infinite simple nearest-neighbor paths paired by a half-turn.

\begin{proof}
Replace $(x,y)$ by the tile $(mx,my)+\{0,\ldots,m-1\}^2$. Rotate local coordinates so that entry is northbound. In straight tiles, including the initial tile, lane $i$ follows $u=i$ from $v=0$ to $m-1$. In a right turn it goes from $(i,0)$ to $(i,m-1-i)$ and then to $(m-1,m-1-i)$. A site $(u,v)$ belongs uniquely to lane $u$ if $u+v\le m-1$ and to lane $m-1-v$ otherwise. The exit at height $m-1-i$ meets the entry of the same lane in the next tile by one eastward step. The map $(X,Y)\mapsto(2m-1-X,m-1-Y)$ carries these tiles onto those of $A'$. Apply the lemma.
\end{proof}

\begin{center}

\captionof{figure}{Initial segments from seven base runs. Dots denote starting sites. Colors distinguish the paths within each panel.}
\end{center}

\section{Indices on the eastward runs}
A column $(i,X)$ contains only the sites with horizontal coordinate $X$ on the eastward runs of lane $i$ of $A$. It does not include other segments of the vertical line. At such a site, we test all $2m$ labels at the same index, even though only one label is physically there. Counts in different lanes can therefore refer to the same index.

Let $i$ denote a lane on the first half, $0\le i<m$, and put $d_i=m-1-2i$. A straight tile contains $m$ sites of that lane. A turn contains $2m-1-2i=m+d_i$ sites. This difference accumulates from one layer to the next.

\paragraph{Proposition 2.} On eastward run $k\ge0$ of lane $i$, the site with abscissa $X$ has ordinate
\[
Y=m(2k+1)+m-1-i
\]
and index
\begin{equation}
n_i(k,X)=8mk^2+(8m+4d_i)k+m+d_i+X. \tag{1}
\end{equation}
The exact range is $-2km+i\le X\le (2k+3)m-1-i$.

\begin{proof}
The coarse walk reaches $(-2k,2k+1)$ after $(4k+1)(4k+2)/2$ steps. Each earlier tile contributes $m$ sites plus the corrections from $4k$ turns. Within this tile the bend occurs $m-1-i$ steps after entry, at abscissa $-2km+i$. Adding $X+2km-i$ steps gives (1). In the last tile of the run the lane turns south at local abscissa $m-1-i$, giving the upper endpoint.
\end{proof}

\begin{center}

\captionof{figure}{A right turn for $m=4$. Arrows show the lane numbers at entry and exit. Squares mark bends. Lane 3 uses just one site, shared by its entry and exit.}
\end{center}

\paragraph{Boundary conventions.} For $m=1$ the formula reduces to $8k(k+1)+1+X$ on $[-2k,2k+2]$. The two labels $6n\pm1$ cover every twin pair except $(3,5)$, since the midpoint of any other pair is divisible by $2$ and $3$.

For $m=2$, lane 1 gives $16k^2+12k+1+X$. This is also the index in the earlier quarter-turn construction: start at the origin, walk in the same directions with lengths $1,3,5,7,\ldots$, and rotate about $(1/2,-1/2)$. After $4k+1$ runs the index is $(4k+1)^2$ and the position is $(-4k,4k+1)$. Adding $X+4k$ gives the stated polynomial. Its original range is $[-4k,4k+3]$, whereas the lane construction uses $[-4k+1,4k+4]$. We keep these boundary conventions separate in the data.

For completeness, the four rotated walks partition the grid. Write $R(x,y)=(1+y,-x)$. At step $j^2$ the first arm is at $R^j(-j,-j)$ by induction: undoing $j$ quarter-turns sends the next run to the segment from $(-j,-j)$ to $(-j,j+1)=R(-j-1,-j-1)$. Before its last step this visits one side of a square shell with one corner omitted. The four rotations cover the whole shell once.

\section{A local test for an entire column}
\paragraph{Four examples.} We use $Wn+B=\{Wn+b:b\in B\}$. In the last two rows we select particular progressions without claiming to exhaust all patterns of that size.

\begin{center}
\begin{tabular}{ccc}
\toprule
Arms & $W$ & $B$\\
\midrule
2 & 6 & $-1,1$\\
4 & 30 & $11,13,17,19$\\
6 & 210 & $97,101,103,107,109,113$\\
8 & 210 & $11,13,17,19,23,29,31,37$\\
\bottomrule
\end{tabular}
\end{center}

For quadruplets $(q,q+2,q+6,q+8)$ with $q>5$, reduction modulo 6 forces $q\equiv5$ and reduction modulo 5 forces $q\equiv1$. Hence $q\equiv11\pmod{30}$, with only $(5,7,11,13)$ omitted. All four rows have $\gcd(b,W)=1$. In each case the quadratic $Wn_i(k,X)+b$ is primitive since every prime in $8mW$ divides $W$. Its discriminant is
\[
W^2(8m+4d_i)^2-32mW\{W(m+d_i+X)+b\}.
\]
A prime dividing $W$ exactly once and not dividing $32m$ divides this expression exactly once. Use $3,3,5$ and $3$, respectively. This proves irreducibility in all four rows.

We call $(i,X)$ \emph{locally admissible} if for every prime $p$ there is a layer at which none of the labels is divisible by $p$. The layer may depend on $p$. The bounds in Proposition 2 omit only finitely many initial layers for fixed $X$.

For odd $p\nmid mW$ all fractions below are read modulo $p$. Completing the square gives
\begin{equation}
n_i(k,X)=8m\left(k+\frac{2m+d_i}{4m}\right)^2+X+\lambda_i,\qquad
\lambda_i=-m-d_i-\frac{d_i^2}{2m}. \tag{2}
\end{equation}
Write $T_p=\{-b/W:b\in B\}$ as a set of distinct residues, $r_p=|T_p|$, and $Q_p=\{8mu^2:u\in\mathbb{F}_p\}$. A prime obstructs a column exactly when
\begin{equation}
X+\lambda_i+Q_p\subseteq T_p. \tag{3}
\end{equation}
Indeed (2) visits precisely the set on the left. Its size is $(p+1)/2$, so only $p\le 2r_p-1$ can obstruct. Primes dividing $W$ never obstruct these examples, and all prime factors of $2m$ divide $W$.

\paragraph{A construction for arbitrary size.} For $r=2m$, choose $W$ as the product of the primes through $2r$ and $B=\{1+jW:0\le j<r\}$. Every column is admissible by (3). For $m>1$, Bertrand's postulate gives a prime $m<q<2m$. Then $q\mid W$ exactly once and $q\nmid 32m$. For $m=1$ take $q=3$. The discriminant argument again applies. This example guarantees local admissibility and irreducibility for every size. The offsets need not have minimal diameter.

\section{The first obstruction in the four examples}
\paragraph{Theorem 3.} In the first three rows every lane and column is locally admissible. For the eight-arm row the only obstructing prime is 11. The excluded values of $X$ modulo 11 are respectively $7,4,2,1$ in lanes $0,1,2,3$.

\begin{proof}
The size bound in (3) leaves no prime to check for twins. For four arms it leaves 7, for six arms 11, and for eight arms 11 and 13. For each remaining prime put $a=X+\lambda_i$ and count the residues $u$ with $8mu^2+a\notin T_p$. The counts below are ordered by $a=0,\ldots,p-1$.

\begin{center}
\begin{tabular}{cccc}
\toprule
Arms & $p$ & $r_p$ & Surviving layer counts\\
\midrule
4 & 7 & 4 & 1,2,4,3,2,4,5\\
6 & 11 & 6 & 5,2,4,6,7,5,3,4,6,8,5\\
8 & 11 & 8 & 4,3,4,0,4,2,5,2,1,4,4\\
8 & 13 & 7 & 6,10,5,3,8,6,3,7,6,7,6,6,5\\
\bottomrule
\end{tabular}
\end{center}

In the eight-arm model $W\equiv1\pmod{11}$. Direct reduction gives
\[
Q_{11}=\{0,2,6,7,8,10\},\qquad T_{11}=\{0,2,3,4,5,7,9,10\}.
\]
Adding 3 to $Q_{11}$ gives a subset of $T_{11}$. The table shows that no other translation works. Formula (2) gives $\lambda_i\equiv7,10,1,2$, proving the claim.
\end{proof}

The term ``obstructed'' refers to divisibility. In the positive layers of this eight-arm example all labels exceed 11, so the excluded columns contain no successes. Conversely, a column passing every local test may still have no observed success in a finite window.

\paragraph{How many columns survive?} Suppose $\gcd(b,W)=1$ for each offset and every prime divisor of $2m$ divides $W$. These assumptions remove the exceptional primes at which (2) is unavailable. For each prime $p\nmid 2mW$ with $p\le 2r_p-1$, let $e_p$ be the number of translates $a$ with $a+Q_p\subseteq T_p$. Equation (2) changes only their positions between lanes. By the Chinese remainder theorem the proportion of locally admissible columns in a complete period is
\begin{equation}
\prod_p (1-e_p/p). \tag{4}
\end{equation}
In the eight-arm example it is $10/11$ in every lane. In the window $-20\le X\le20$ the four lanes contain respectively $4,4,4,3$ excluded columns. The congruence classification accounts for all 15 without any primality tests.

In particular, for lane 1 the excluded columns are $X\equiv4\pmod{11}$. This proves the distinction in Section 1. The obstruction concerns only the selected segments of that lane, not every site of an entire vertical line.

Residue collisions matter even without an obstruction. In the last row modulo 13, the labels with offsets 11 and 37 impose the same test. Counting them twice would give an incorrect density and an incorrect variance.

\section{Covariance between lanes and columns}
Let $P$ be a finite set of odd primes not dividing $mW$ with $r_p<p$. Let $\nu_{p,i}(X)$ count excluded layer residues. Define
\[
D_i(X)=\prod_{p\in P}\left(1-\nu_{p,i}(X)/p\right),\qquad
B_P=\prod_{p\in P}\left(1-r_p/p\right),\qquad
R_i=D_i/B_P.
\]
The first product is the exact fraction of surviving layers over a complete period, and the second is its counterpart for unrestricted indices. Kowalski \cite{kowalski}, Prop.~5.2 averages singular series of families $f_j(t+h_\ell)$ over tuples of input shifts in growing boxes. Here the offsets stay fixed and $X$ enters as a common additive shift in the output of (1). We average a finite product over one exact period.

\paragraph{Theorem 4.} Average $X$ uniformly modulo $\prod_{p\in P}p$. For lanes $i,j$ and an integer shift $h$ put $\delta_p=h+\lambda_j-\lambda_i$ and $s_p=|T_p\cap(T_p-\delta_p)|$. Then $\mathbb{E}R_i=1$ and
\begin{equation}
\operatorname{Cov}(R_i(X),R_j(X+h))=\prod_{p\in P}\left(1+\frac{ps_p-r_p^2}{p(p-r_p)^2}\right)-1. \tag{5}
\end{equation}

\begin{proof}
Write $\chi$ for the quadratic character modulo $p$, extended by zero. Equation (2) gives
\[
\nu_{p,i}(X)-r_p=\sum_{t\in T_p}\chi\left((t-X-\lambda_i)/(8m)\right).
\]
Each term has mean zero. For two terms in the shifted product the character arguments have identical slopes. If their zeros coincide, the sum over $X$ is $p-1$. Otherwise the ratio of the two arguments assumes each field value except 1 once away from its pole. Its character equals that of the product, and the pole contributes zero to the original sum. The sum is therefore $-1$. Exactly $s_p$ pairs coincide, so the mean product of the two centered root counts is $s_p-r_p^2/p$. Dividing by $(p-r_p)^2$ and adding 1 gives the local second moment. Independence of the residue coordinates under the complete-period average proves (5).
\end{proof}

Taking $j=i$ and $h=0$ yields
\begin{equation}
\operatorname{Var}(R_i)=\prod_{p\in P}\left(1+\frac{r_p}{p(p-r_p)}\right)-1. \tag{6}
\end{equation}
For any fixed $P$, the Chinese remainder theorem supplies $h$ with $\delta_p=0$ for all $p\in P$. The next question is whether the same integer works as $P$ changes.

\section{Which lanes align for every sieve?}
Write $D_{i,P}$ to make the choice of primes explicit. A shift $h\in\mathbb{Z}$ aligns lanes $i,j$ if $D_{j,P}(X+h)=D_{i,P}(X)$ for all integers $X$ and all finite $P$ allowed in Section 6. This asks for a single shift before choosing any primes.

\paragraph{Theorem 5 (fixed translations).} Two lanes align if and only if
\begin{equation}
m\mid 2(i-j)(i+j+1). \tag{7}
\end{equation}
When it exists, the unique shift is $h=\lambda_i-\lambda_j=2(i-j)(2m-1-i-j)/m$. In particular, the mirror lane $j=m-1-i$ satisfies
\begin{equation}
D_{m-1-i,P}(X-2d_i)=D_{i,P}(X). \tag{8}
\end{equation}

\begin{proof}
For a singleton $P=\{p\}$, (6) gives strictly positive variance since $0<r_p<p$. Thus the local profile is nonconstant. A nonzero translation of $\mathbb{F}_p$ is a single cycle, so the only period is zero. By (2), alignment forces $h+\lambda_j-\lambda_i=0$ modulo $p$. All sufficiently large primes are allowed. Clearing the denominator $2m$, an integer divisible by all of them must vanish. Conversely, the rational equality gives alignment prime by prime whenever $h$ is integral. Expanding the difference yields (7), and $d_{m-1-i}=-d_i$ gives (8).
\end{proof}

\paragraph{Corollary 6 (number of classes).} Write $m=2^a\prod_{q\ \mathrm{odd}}q^{e_q}$ with the product over odd prime divisors. The number of lane classes up to fixed translation is
\begin{equation}
2^{\max(a-2,0)}\prod_{q\mid m,\ q\ \mathrm{odd}}\left(1+\frac{1}{2}\sum_{t=0}^{\lfloor(e_q-1)/2\rfloor}\varphi(q^{e_q-2t})\right). \tag{9}
\end{equation}

\begin{proof}
By (7) we count the residues of $2i(i+1)$ modulo $m$. The Chinese remainder theorem separates the prime powers. At odd $q$, the identity $2[2i(i+1)]+1=(2i+1)^2$ reduces the count to squares. Besides zero, a square of valuation $2t<e_q$ is $q^{2t}$ times a unit square modulo $q^{e_q-2t}$. Squaring on the units has kernel $\{1,-1\}$, giving the indicated half. Modulo $2^a$ the values are precisely the multiples of four. Indeed $i(i+1)$ attains every even residue modulo $2^b$: start modulo 2 and lift from $b$ to $b+1$ by choosing $i$ or $i+2^b$, whose values differ by $2^b$ modulo $2^{b+1}$. This gives the first factor, including $a=0,1$.
\end{proof}

For $m=3$ the classes are $\{0,2\}$ and $\{1\}$. For $m=4$ all lanes align. Translation preserves the local densities even when observed prime counts differ.

\section{Counting prime constellations}
\paragraph{Index window.} For $0\le n<10^6$ we sieved each progression $Wn+b$ by all primes up to the square root of its largest label, retaining a label equal to the divisor and rejecting labels below 2. This gave 37,915 twin pairs, 1,951 quadruplets, 127 sextuplets and 5 octuplets. The last five indices are $0,75048,122183,445838,868588$. These counts pertain to the specified progressions.

\paragraph{Column window.} For each $i$, take $-20\le X\le 20$ and $1\le k\le 10{,}000$ subject to the bounds in Proposition 2. After screening by primes through 23 with the same equality exception, we tested the remaining labels for primality. The only eight-arm success in this window occurs at $(i,X,k)=(1,16,1673)$. Its index is 89,625,977 and the smallest label is 18,821,455,181. The two windows overlap, so their totals cannot be added.

For each column let $N_{iX}$ be its number of eligible layers and $C_{iX}$ its success count. We use
\[
P_{97}=\{p\ \mathrm{prime}: p\le 97,\ p\nmid 2mW\}.
\]
The table reports Pearson correlations $\rho$ of $C_{iX}/N_{iX}$ with $D_{i,P_{97}}(X)$ across the 41 values of $X$ in each lane. Blocked columns are included. A dash denotes zero variation in the observed rate.

\begin{table}[h]
\centering
\caption{Results for all ten lanes on the first base walk.}
\begin{tabular}{cccccc}
\toprule
Arms & Lane & Eligible sites & Successes & Blocked columns & $\rho$\\
\midrule
2 & 0 & 409,838 & 8,326 & 0 & 0.988\\
4 & 0 & 409,939 & 220 & 0 & 0.797\\
4 & 1 & 409,931 & 246 & 0 & 0.834\\
6 & 0 & 409,970 & 10 & 0 & 0.382\\
6 & 1 & 409,965 & 4 & 0 & 0.241\\
6 & 2 & 409,960 & 5 & 0 & 0.011\\
8 & 0 & 409,983 & 0 & 4 & ---\\
8 & 1 & 409,980 & 1 & 4 & $-0.083$\\
8 & 2 & 409,977 & 0 & 4 & ---\\
8 & 3 & 409,974 & 0 & 3 & ---\\
\bottomrule
\end{tabular}
\end{table}

Of 164 eight-arm columns, 15 are obstructed and 148 of the remaining 149 recorded no success. The single event in lane 1 determines its entire observed profile. Its negative correlation carries little information about the underlying prime distribution. Even the six-arm lanes contain at most ten successes each.

Equation (8) predicts exact agreement for all 150 distinct mirror comparisons whose translated coordinates remain inside this window. Direct enumeration confirmed each equality. In contrast, the four-arm lanes recorded 220 and 246 successes in the common observation window. Equality of translated densities imposes no equality of these totals.

\section{How much difference does 5 make?}
For twins, reduction modulo 5 excludes $n\equiv1,4$. Substituting (1) shows that $X=0$ retains two of five layer classes and $X=1$ retains five. Omitting 5 therefore reverses the density ordering of these two columns. Both calculations use the same observed prime counts.

\begin{center}
\captionof{table}{Twin-pair density at two neighboring columns.}
\begin{tabular}{cccc}
\toprule
$X$ & Density without 5 & Factor at 5 & Full density through 97\\
\midrule
0 & 0.205943 & $2/5$ & 0.082377\\
1 & 0.184710 & $5/5$ & 0.184710\\
\bottomrule
\end{tabular}%
\captionof{figure}{Bars count twin pairs in lane 0 and quadruplets in lane 1 of the four-arm model. These lanes recover the two earlier index polynomials. Each curve is $N_{iX}D_{i,P}(X)$ multiplied by a constant chosen to match the observed total in its panel. The dashed comparison removes 5. For quadruplets $5\mid W$, so both choices coincide.}
\end{center}

Across the 41 twin columns, removing 5 changes 33 densities and lowers the correlation from 0.9884 to 0.6931. The other models already exclude 5 through their choice of $W$. The comparison measures how a local factor changes the shape of a fitted profile. The data and the densities share divisibility conditions. This is an in-sample description, not an independent test of a prime-value conjecture.

Two smaller checks use the earlier conventions. Through layer 5,000 the twin columns 0 and 1 have 94 and 204 successes. In the quarter-turn construction, columns 2 and 3 have 19 and 1 through layer 10,000. Their respective surviving fractions modulo 7 are $5/7$ and $1/7$. The change of endpoints in Section 3 is accounted for separately in these checks.

\section{What the local results leave open}
For the four models in Section 4, every column passing (3) gives a family of distinct irreducible quadratics with positive leading coefficients and no fixed prime divisor of their product. For such a column the Bateman--Horn conjecture \cite{bateman,aletheia} predicts a count of successes through layer $K$ asymptotic to
\[
\frac{K}{(2\log K)^{2m}}\prod_{p\ \mathrm{prime}}\frac{1-\nu_{p,i}(X)/p}{(1-1/p)^{2m}}.
\]
Here the root count includes all primes, with zero roots at primes dividing $W$. The factor 2 in the logarithm comes from the quadratic degrees. For fixed $X$ only finitely many initial layers lie outside the geometric bounds. A prediction for every fixed column is stronger than the prime-tuple prediction \cite{hardy,bateman} of infinitely many successes over unrestricted indices in the same progression.

For the two columns that opened this paper, the distinction is now precise. No extension to higher layers can produce a success in lane 1, column 4 of the eight-arm model. In a separate search we extended lane 1, column 5 to $1\le k\le 50{,}000{,}000$. For $n=32k^2+36k+10$ we removed layer classes with a divisor through 997, then tested the survivors. Even this larger window yielded no success. Theorem 3 nevertheless rules out any fixed prime obstruction there. Establishing prime values in a given admissible column requires information beyond these finite averages.

\paragraph{Reproducibility.} The scripts check unit steps and disjointness for $1\le m\le 12$ over 60 base runs, re-evaluate all 410 densities using (2), and check all 82 earlier column counts. They test (5) in 300 cases using exact rational arithmetic and compare (9) with direct residue counts for $1\le m\le 1000$. These finite checks supplement the proofs.

\paragraph{Contributions and use of AI.} Hugejile Liang proposed the research problems, the principal claims and the overall research design, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) assisted in parts of the derivations, in literature and novelty searches, in writing and checking numerical code and examples, and in drafting and revising the text. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.

\end{document}